\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,booktabs,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\wsat}{\operatorname{wsat}}
\newcommand{\Span}{\operatorname{span}_{\F}}
\newcommand{\dimtwo}{\dim_{\F}}

\title{Six-cycle weak saturation in rectangular grids\\and cycle weak saturation in ladders}
\author{Robert Barritz}
\date{23 October 2026\\\small Preprint, Version 1}

\begin{document}
\maketitle
\begin{abstract}
A spanning subgraph of a host graph is weakly saturated with respect to a cycle if its missing edges can be restored one at a time, each restoration completing a new copy of that cycle. We prove that the minimum seed size for six-cycles in the rectangular grid $P_a\square P_b$ is $ab$ for every $a,b\ge2$. We also determine the minimum for every even cycle in a ladder:
\[
\wsat(P_2\square P_n,C_{2\ell})
 =2n-1+\min\{n-1,\ell-2\}\qquad(n\ge1,\ \ell\ge2).
\]
Both formulas hold with or without a requirement that the seed contain no target cycle. The proofs give explicit seeds and complete restoration orders. Their lower bounds come from the binary span of the target cycles: a face-parity hyperplane for six-cycles, and independent intervals of faces for ladders. We compute these spans exactly and explain why each construction attains the corresponding linear-algebraic bound.
\end{abstract}

\section{Introduction and results}

Weak saturation asks how few edges can initiate a process that fills a prescribed host. The restriction that each new edge complete a specified graph makes the geometry of the host relevant. When both grid sides are at least two, no spanning tree suffices for six-cycles: a six-cycle always encloses two unit faces, and this parity restriction persists through every restoration.

Let $P_t$ denote the path on $t$ vertices. Put $G_{a,b}=P_a\square P_b$, with vertices $(i,j)$ for $0\le i<a$ and $0\le j<b$. We draw row indices $i$ increasing downward and column indices $j$ increasing to the right. Two vertices are adjacent when they differ by one in exactly one coordinate. All cycles in this paper are ordinary simple cycles. They may have chords in the host or in the current graph.

A \emph{seed} is a spanning subgraph $S$ of the host $G$. A \emph{restoration order} for $S$ lists every edge of $E(G)\setminus E(S)$ exactly once, so that each listed edge belongs to a target cycle all of whose other edges lie in $S$ or earlier in the list. Call $S$ \emph{completing} if it has a restoration order. The minimum $|E(S)|$ over completing seeds is $\wsat(G,C_t)$; the whole host is completing via the empty order. We initially impose no target-freeness assumption on $S$. If the host contains no $C_t$, its only completing seed is the whole host. We will separately exhibit optimal seeds containing no $C_t$, so the same results hold under that additional convention.

\begin{theorem}[Six-cycles]\label{thm:c6}
For all integers $a,b\ge2$,
\[
\wsat(G_{a,b},C_6)=ab.
\]
There is an attaining seed containing no six-cycle. The binary span of all six-cycle edge vectors has dimension
\[
(a-1)(b-1)-1.
\]
\end{theorem}

\begin{theorem}[All even cycles in ladders]\label{thm:ladder}
For all integers $n\ge1$ and $\ell\ge2$,
\[
\wsat(P_2\square P_n,C_{2\ell})
 =2n-1+\min\{n-1,\ell-2\}.
\]
There is an attaining seed containing no $C_{2\ell}$. The binary span of these cycle vectors has dimension $\max\{n-\ell+1,0\}$.
\end{theorem}

The ladder formula includes short hosts and absent targets. For example, it is $2n-1$ for squares, $2n$ for six-cycles when $n\ge2$, and $3n-3$ for the Hamilton cycle $C_{2n}$ when $n\ge2$. When $\ell>n$ it gives all $3n-2$ host edges.

Morrison, Noel and Scott~\cite[Theorem~1.8]{MNS} prove $\wsat(P_k^d,C_{2\ell})=k^d-1$ when $d\ge\ell\ge2$, where $P_k^d$ denotes the Cartesian product of $d$ copies of $P_k$, and ask in Question~4.9 about the range $d<\ell$. Theorem~\ref{thm:c6} answers its square-grid specialization $d=2$, $\ell=3$, $k\ge3$ (the range containing a six-cycle), and also treats unequal side lengths. Its value $k^2$ is one more than the tree value $k^2-1$ in the earlier parameter range. The second theorem describes the different behavior forced by having just two rows. Our use of cycle vectors is a binary specialization of the standard linear-algebraic method; compare Lemma~3.1 of~\cite{MNS}, attributed there to Balogh, Bollob\'as, Morris and Riordan. We give the required argument explicitly.

The companion paper~\cite{Proper} treats proper even cycles of length at least eight in rectangles with both sides at least three. Its statement excludes six-cycles and does not give the arbitrary-cycle ladder formula. Here the proofs are local and self-contained: after the common algebra in Section~\ref{sec:linear}, Section~\ref{sec:c6} explains the parity obstruction and a three-stage order, and Section~\ref{sec:ladder} reduces ladder cycles to intervals. The constructive proofs cover the boundary cases without a finite search.

\section{The common linear-algebraic bound}\label{sec:linear}

For a finite graph $G$, identify an edge set with its incidence vector in $\F^{E(G)}$. Vector addition is symmetric difference. Let $W_t(G)$ be the subspace spanned by the edge sets of all simple $t$-cycles of $G$. This is the full target-cycle span, rather than the span of a selected witness list.

\begin{lemma}[Cycle-span lower bound]\label{lem:quotient}
Every completing seed $S$ for $C_t$ in $G$ satisfies
\[
 |E(S)|\ge |E(G)|-\dimtwo W_t(G).
\]
Moreover, the cycle witnesses chosen along any restoration order are linearly independent.
\end{lemma}
\begin{proof}
Pass to the quotient $Q=\F^{E(G)}/W_t(G)$, writing $[e]$ for the image of the coordinate vector of edge $e$. If adding $e$ completes a cycle $C$, then
\[
 [e]=\sum_{f\in E(C)\setminus\{e\}}[f].
\]
All edges on the right are already present. Induction along a restoration order shows that the images of the seed edges span every $[e]$, and hence span $Q$. Thus $|E(S)|\ge\dimtwo Q=|E(G)|-\dimtwo W_t(G)$. No property of the seed beyond its completing order was used.

For independence, let $e_1,\ldots,e_m$ be the restored edges and $C_1,\ldots,C_m$ their witnesses. In a nonzero linear combination choose the largest index $j$ occurring. Edge $e_j$ occurs in $C_j$ and in none of $C_1,\ldots,C_{j-1}$, since it was absent when those cycles were completed. Its coordinate cannot cancel.
\end{proof}

The second assertion also explains how an optimal order can prove a span formula: its number of restorations gives a matching lower bound on the dimension. It does not assert that linear-algebraic lower bounds are sharp for every weak-saturation problem.

\subsection{Face coordinates}\label{subsec:faces}
The grid $G_{a,b}$ is connected and has
\[
 |V|=ab,\qquad |E|=2ab-a-b,\qquad N_f=(a-1)(b-1)
\]
bounded unit faces. Write
\[
 h_{i,j}=\{(i,j),(i,j+1)\},\qquad
 v_{i,j}=\{(i,j),(i+1,j)\}
\]
for horizontal and vertical edges. The boundary vector of the face with upper-left vertex $(i,j)$ is
\[
 f_{i,j}=h_{i,j}+h_{i+1,j}+v_{i,j}+v_{i,j+1},
 \qquad 0\le i<a-1,\quad 0\le j<b-1.
\]

\begin{lemma}\label{lem:facebasis}
The $N_f$ vectors $f_{i,j}$ form a basis of the binary cycle space of $G_{a,b}$.
\end{lemma}
\begin{proof}
In any nonempty collection of selected faces, take $f_{i,j}$ in the topmost selected row. Its top edge $h_{i,j}$ belongs only to this face and, when $i>0$, to $f_{i-1,j}$. The latter face is not selected, so $h_{i,j}$ survives in the sum. The face vectors are independent. Every face boundary is a cycle vector, and the binary cycle space of a connected graph has dimension $|E|-|V|+1=N_f$. The independent face vectors consequently form a basis.
\end{proof}

The standard dimension formula follows, for example, by fixing a spanning tree: each edge outside the tree supplies its unique fundamental cycle, and these $|E|-|V|+1$ cycles form a basis. Thus the face-coordinate argument needs no assumption about a planar drawing beyond the stated grid geometry.

\section{Six-cycles in a rectangle}\label{sec:c6}

\subsection{The parity obstruction}
\begin{lemma}[Domino geometry]\label{lem:domino}
Every simple six-cycle in the square lattice is the perimeter of two adjacent unit faces. Conversely, each such perimeter is a simple six-cycle.
\end{lemma}
\begin{proof}
A closed lattice walk takes as many right steps as left steps and as many up steps as down steps. A simple cycle must use both coordinate directions. Each of its horizontal and vertical step counts is positive and even, so the pair is $(4,2)$ or $(2,4)$. In the first case there is one upward and one downward step. They cannot be consecutive around the cycle, since that would immediately retrace an edge. Deleting them leaves two nonempty horizontal paths, one in each of two adjacent rows. Each path joins the columns $p$ and $q$ of the vertical steps, with $p\ne q$ since the path is nonempty and cannot repeat a vertex. A simple path in a line is monotone, so both paths have length $|p-q|$. The two paths contain four edges in total, so $|p-q|=2$. The cycle is a rectangle of height one and width two. Transposing handles the other case. The converse follows by listing the six perimeter vertices.
\end{proof}

In face coordinates a domino vector is $f+g$ for two adjacent faces. Define the linear functional
\[
 \phi\Bigl(\sum_{i,j}x_{i,j}f_{i,j}\Bigr)=\sum_{i,j}x_{i,j}\in\F.
\]
By Lemma~\ref{lem:facebasis}, $\phi$ is a well-defined linear functional on the cycle space, which contains $W_6(G_{a,b})$. Every six-cycle lies in $\ker\phi$. The functional is nonzero because it takes value one on a unit face. Hence
\begin{equation}\label{eq:c6spanupper}
 \dimtwo W_6(G_{a,b})\le N_f-1.
\end{equation}
Lemma~\ref{lem:quotient} now gives
\[
 \wsat(G_{a,b},C_6)\ge(2ab-a-b)-(N_f-1)=ab.
\]
This lower bound applies to every completing seed, including seeds that already contain target cycles. In face coordinates, every restoration witness has even parity, so their span contains no odd-parity face vector.

\subsection{The seed and its restoration order}
Using the edge notation of Section~\ref{subsec:faces}, the seed consists of every horizontal edge, every vertical edge in column zero, and the single edge $v_{0,1}$:
\begin{equation}\label{eq:comb}
 E(S)=\{h_{i,j}:0\le i<a,\ 0\le j<b-1\}
 \cup\{v_{i,0}:0\le i<a-1\}\cup\{v_{0,1}\}.
\end{equation}
It has $a(b-1)+(a-1)+1=ab$ edges. Before $v_{0,1}$ is included, the graph is a comb tree, consisting of all horizontal rows joined by column zero: each horizontal row is a path and column zero links the rows without a cycle. The extra edge creates exactly the top-left square. Thus the seed's only cycle has length four, and it is $C_6$-free.

Only vertical edges are missing. Restore them in the following three stages; within each stage take rows $i$ in increasing order and, for each row, the indicated columns in increasing order.
\begin{enumerate}
\item For each $0\le i<a-1$, restore $v_{i,2},v_{i,4},\ldots$ while the column is less than $b$.
\item Restore $v_{1,1},v_{2,1},\ldots,v_{a-2,1}$ in this order.
\item For each $0\le i<a-1$, restore $v_{i,3},v_{i,5},\ldots$ while the column is less than $b$.
\end{enumerate}

For stages 1 and 3, the target $v_{i,j}$ has the six-cycle witness obtained by closing the following list:
\begin{equation}\label{eq:horizontalwitness}
 (i,j-2),(i,j-1),(i,j),(i+1,j),(i+1,j-1),(i+1,j-2).
\end{equation}
Its four horizontal edges are in the seed. The other vertical edge is $v_{i,j-2}$, which is either initial or was restored earlier in that stage. In stage 3 the starting edge $v_{i,1}$ is present after stage 2.

For stage 2, the witness for $v_{i,1}$, $1\le i<a-1$, is the closure of
\begin{equation}\label{eq:verticalwitness}
 (i-1,0),(i-1,1),(i,1),(i+1,1),(i+1,0),(i,0).
\end{equation}
The two column-zero edges and the two horizontal edges are initial. The remaining right-hand edge $v_{i-1,1}$ is initial at $i=1$ and otherwise precedes the target. Both displayed lists have six distinct vertices and stay inside the host. In each case precisely the target is missing.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.72cm,y=-.72cm]
 \foreach \i in {0,...,3}{\foreach \j in {0,...,3}{\draw[gray!40] (\j,\i)--(\j+1,\i);}}
 \foreach \i in {0,...,2}{\foreach \j in {0,...,4}{\draw[gray!40] (\j,\i)--(\j,\i+1);}}
 \foreach \i in {0,...,3}{\draw[blue,very thick] (0,\i)--(4,\i);}
 \draw[blue,very thick] (0,0)--(0,3);\draw[blue,very thick] (1,0)--(1,1);
 \foreach \i in {0,...,3}{\foreach \j in {0,...,4}{\fill (\j,\i) circle(1.5pt);}}
 \node at (2,-.65){Seed on $G_{4,5}$};
 \begin{scope}[xshift=6cm]
 \foreach \i in {0,...,3}{\draw[gray] (0,\i)--(4,\i);}
 \foreach \i in {0,...,2}{\draw[gray] (0,\i)--(0,\i+1);\draw[gray] (1,\i)--(1,\i+1);}
 \foreach \i in {0,...,2}{\foreach \j in {2,4}{\draw[teal,very thick] (\j,\i)--(\j,\i+1);\node[right,teal,font=\scriptsize] at (\j,\i+.5){1};}}
 \foreach \i in {1,2}{\node[right,orange!80!black,font=\scriptsize] at (1,\i+.5){2};\draw[orange,very thick] (1,\i)--(1,\i+1);}
 \foreach \i in {0,...,2}{\draw[purple,very thick] (3,\i)--(3,\i+1);\node[right,purple,font=\scriptsize] at (3,\i+.5){3};}
 \foreach \i in {0,...,3}{\foreach \j in {0,...,4}{\fill (\j,\i) circle(1.5pt);}}
 \node at (2,-.65){Stages of restoration};
 \end{scope}
\end{tikzpicture}
\caption{The six-cycle seed and its three stages. Initial edges are blue in the left panel and grey in the right panel. Stage 1 propagates through even columns, stage 2 propagates down column one, and stage 3 propagates through the remaining odd columns. The digits label stages, not individual edge times.}\label{fig:comb}
\end{figure}

\paragraph{Worked instance.}
For $a=4,b=5$, the seed in Figure~\ref{fig:comb} has 20 edges. Stage 1 adds
\[
v_{0,2},v_{0,4},v_{1,2},v_{1,4},v_{2,2},v_{2,4};
\]
stage 2 adds $v_{1,1},v_{2,1}$, and stage 3 adds $v_{0,3},v_{1,3},v_{2,3}$. For example, $v_{1,1}$ uses the height-two domino on rows $0,1,2$ and columns $0,1$; $v_{1,3}$ later uses the width-two domino on rows $1,2$ and columns $1,2,3$. The 11 restored edges fill the 31-edge host.

\paragraph{Boundaries and completion.}
If $a=2$, stage 2 is empty and $v_{0,1}$ already provides the start for stage 3. If $b=2$, stages 1 and 3 are empty and stage 2 fills column one. At $a=b=2$ every stage is empty and the seed is the full square, which contains no six-cycle. In general, stage 1 fills the nonzero even columns, stage 2 fills column one, and stage 3 fills all remaining odd columns. Thus every missing edge appears exactly once. The upper bound matches the lower bound and proves the exact-value and freeness assertions of Theorem~\ref{thm:c6}.

\subsection{The full span and a reusable interpretation}
There are $|E|-ab=N_f-1$ restorations. By Lemma~\ref{lem:quotient} their witnesses are independent, and~\eqref{eq:c6spanupper} shows that they form a basis of $W_6(G_{a,b})$. In particular,
\[
 W_6(G_{a,b})=\ker\phi.
\]
One can also see the equality directly. The graph whose vertices are the unit faces, with adjacent faces joined, is connected. Sums of adjacent pairs along a path give $f+g$ for any two faces $f,g$. Fixing one face then spans every even-cardinality face vector. This recovers the same hyperplane, including the single-face case, where it is zero.

The extra seed edge has a precise role: every completing seed must already contain a cycle enclosing an odd number of unit faces. To see this, write $Z(H)$ for the binary cycle space of the current graph. If adding $e$ completes witness $C$, then
\[
 Z(H+e)=Z(H)+\Span\{C\}.
\]
Indeed, adding $C$ to a cycle-space vector containing $e$ cancels $e$, leaving a vector of $Z(H)$. Iterating gives $Z(G_{a,b})=Z(S)+\Span\{C_1,\ldots,C_m\}$. Every witness has $\phi=0$, but a unit face has $\phi=1$, so some vector of $Z(S)$ has $\phi=1$. Decomposing that vector into simple cycles shows that one such cycle also has $\phi=1$. Its face coordinates are precisely the faces it encloses. In particular, no forest can be completing. The square in the comb seed supplies this odd-face cycle, and the domino witnesses span the even-face subspace.

\section{Cycles in a ladder}\label{sec:ladder}

Use vertices $(0,j),(1,j)$, $0\le j<n$. The horizontal edges form the two \emph{rails}, and $r_j=\{(0,j),(1,j)\}$ is the rung in column $j$. There are $2(n-1)$ rail edges and $n$ rungs.

\subsection{Geometry and the interval basis}
\begin{lemma}\label{lem:laddergeometry}
Every simple cycle in $P_2\square P_n$ consists of two rungs $r_p,r_q$ and the two rail paths from column $p$ to column $q$, where $0\le p<q<n$. We call this the perimeter between those rungs. Its length is $2(q-p)+2$.
\end{lemma}
\begin{proof}
Let $p,q$ be the least and greatest columns met by the cycle. A single column has no cycle, so $p<q$. For each cut between columns $j$ and $j+1$, with $p\le j<q$, the cycle must cross from one side to the other and return. A cycle crosses a cut an even number of times, and the ladder has only two edges across this cut. Hence it uses both rail edges there. This forces both entire rail paths between $p$ and $q$. At each intermediate column these paths already supply degree two at both vertices, so no internal rung belongs to the cycle. At columns $p$ and $q$, degree two forces the endpoint rungs. Counting gives two rail paths of length $q-p$ and two rungs.
\end{proof}

Set $L=\ell-1\ge1$ and write $f_j=f_{0,j}$ for the ladder faces. By the lemma, a $C_{2\ell}$ has endpoints $p,p+L$. Its perimeter is the sum of the intervening faces: every interior rung occurs twice and cancels over $\F$. If $n\ge\ell$, its face vector is
\begin{equation}\label{eq:interval}
 I_p=f_p+f_{p+1}+\cdots+f_{p+L-1},\qquad 0\le p<n-L,
\end{equation}
where $f_0,\ldots,f_{n-2}$ are the unit-square boundaries. These are all the target cycles. The faces are independent by Lemma~\ref{lem:facebasis} applied to $G_{2,n}$ (here $n\ge\ell\ge2$). Hence these interval vectors are independent: in any nonempty sum, the least starting index $p$ has coefficient one at face $p$, since every other selected interval starts farther right. Therefore
\begin{equation}\label{eq:ladderspan}
 \dimtwo W_{2\ell}(P_2\square P_n)=\max\{n-L,0\}.
\end{equation}
If $n\le L$, no pair of columns is $L$ apart and there are no target cycles; this explains the zero case directly, including $n=1$.

Applying Lemma~\ref{lem:quotient} to the $3n-2$ host edges gives
\begin{align*}
 \wsat(P_2\square P_n,C_{2\ell})
 &\ge3n-2-\max\{n-L,0\}\\
 &=2n-1+\min\{n-1,L-1\}.
\end{align*}
The last expression is the stated bound because $L-1=\ell-2$. Its piecewise interpretation is $2n+\ell-3$ when $n\ge\ell$ and $3n-2$ when $n<\ell$.

\subsection{Rung propagation attains the bound}
Keep both rails and the first $\min\{n,L\}$ consecutive rungs. The seed has
\[
 2(n-1)+\min\{n,L\}
   =2n-1+\min\{n-1,L-1\}
\]
edges. If $n\le L$, this is the full host and no restoration is needed. Otherwise, restore
\begin{equation}\label{eq:rungorder}
 r_L,r_{L+1},\ldots,r_{n-1}
\end{equation}
in increasing order. To restore $r_j$, use the perimeter between columns $j-L$ and $j$. Its left rung is already present, either initially or because its index is smaller than $j$. Every rail edge is initial, and the right rung is the target. The perimeter has $2L+2=2\ell$ edges, so this is a legal restoration. Equivalently, the initial $L$ rungs start one propagation in each residue class modulo $L$.

The seed is target-free. By Lemma~\ref{lem:laddergeometry}, any target cycle would require two present rungs whose indices differ by $L$. Initially the available rung indices lie in $0,\ldots,\min\{n,L\}-1$, whose diameter is strictly less than $L$. This proves all remaining assertions of Theorem~\ref{thm:ladder}.

\paragraph{Worked instance and endpoints.}
For $n=8$, $\ell=4$, take $L=3$. Both rails and rungs $r_0,r_1,r_2$ give 17 seed edges. Restore $r_3,r_4,r_5,r_6,r_7$ using the left rungs $r_0,r_1,r_2,r_3,r_4$, respectively. These five witnesses correspond exactly to the five intervals in~\eqref{eq:interval}; their independent vectors account for the five-edge difference between the 22-edge host and the seed.

At $\ell=2$, $L=1$: one initial rung and the rails form a spanning tree, and consecutive squares fill the ladder. At $\ell=n\ge2$, only the outer Hamilton cycle is available, and one edge can be omitted. At $\ell>n$, no target exists, so every host edge is required. At $n=1$, the host is a single rung, and the formula gives one.

For $n\ge2$, the two theorems agree on two-row grids: at $a=2$, $b=n$ and $\ell=3$, both give seed size $2n$ and span dimension $n-2$. The comb seed is exactly the ladder seed with $L=2$; stages 1 and 3 propagate the two rung residue classes modulo two, while stage 2 is empty.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.72cm,y=-.8cm]
 \draw[blue,very thick] (0,0)--(7,0);\draw[blue,very thick] (0,1)--(7,1);
 \foreach \j in {0,1,2}{\draw[blue,very thick] (\j,0)--(\j,1);}
 \draw[gray,very thick] (3,0)--(3,1);
 \foreach \j in {5,...,7}{\draw[gray,dashed] (\j,0)--(\j,1);}
 \draw[orange!85!black,very thick] (1,0)--(4,0);
 \draw[orange!85!black,very thick] (1,1)--(4,1);
 \draw[orange!85!black,very thick] (1,0)--(1,1);
 \draw[orange!85!black,very thick,dashed] (4,0)--(4,1);
 \foreach \j in {0,...,7}{\fill(\j,0)circle(1.5pt);\fill(\j,1)circle(1.5pt);\node[below,font=\small]at(\j,1){$\j$};}
 \node[above,font=\small]at(3.5,0){State just before restoring $r_4$};
\end{tikzpicture}
\caption{The $n=8$, $\ell=4$ ladder just before restoring $r_4$. Initial edges are blue, the previously restored rung $r_3$ is solid grey, and future rungs $r_5,r_6,r_7$ are dashed grey. The orange eight-cycle uses initial rung $r_1$; its dashed right rung $r_4$ is the sole missing witness edge. The orange solid segments highlight edges already present. Rungs $r_2$ and $r_3$ are present chords, permitted because the cycle need not be induced.}
\end{figure}

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Exact scope.}
The first theorem covers all rectangles with $a,b\ge2$; it includes the $2\times2$ host with an empty order. If a side equals one, the host is a path and its $C_6$ weak-saturation number is $ab-1$, since no cycle is present. The second theorem covers every $n\ge1$ and $\ell\ge2$, with absent targets explicitly included. The lower bounds concern ordinary completing seeds without added hypotheses. The displayed seeds separately show that requiring initial target-freeness does not alter either minimum. The statements and proofs concern ordinary cycles: the witness in~\eqref{eq:verticalwitness} has the already present chord $h_{i,0}$, and ladder witnesses may have present interior rungs. No induced-cycle analogue is asserted.

\paragraph{Further directions.}
The shared principle is to identify the target-cycle span and then realize a complete order that attains its codimension. For six-cycles this is face parity; for ladders it is interval independence. Neither principle asserts that a span bound must be sharp in another host. Longer cycles in wider grids require different geometry; the proper-cycle construction in~\cite{Proper} is one complementary result. Classification of all optimal seeds, or a description of which prescribed restoration orders work, is separate from the explicit attaining constructions proved here.

\paragraph{Research standard, status and verification.}
Research preparation and assurance reporting follow AIM-R v2.6 Accepted~\cite{AIMR}. The exact-value, target-free-attainment and full-span conclusions of Theorems~\ref{thm:c6} and~\ref{thm:ladder} have established status under its mechanical verification route at the scopes documented in the accompanying Public Research Assurance Record. This classification is separate from human specialist peer review and repository publication.

The paper gives complete mathematical arguments for its cycle classifications (Lemmas~\ref{lem:domino} and~\ref{lem:laddergeometry}), lower bounds, seeds, chronology, target-freeness and span formulas. Corresponding Lean 4 proofs cover the stated exact-value and span theorems; separate checked interfaces identify the printed three-stage order (stage, then row, then column) and the increasing-rung order. The report lists the fully elaborated statements and their correspondence to this exposition. The formal trust base is Lean 4.19.0 with pinned Mathlib dependencies and the standard logical axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Finite examples illustrate the arguments and test implementations; they do not establish the unrestricted parameter ranges.

\paragraph{AI assistance and actual human assessment.}
AI assistance was substantive. OpenAI Codex/GPT systems contributed derivations, formalization, software, checking and exposition; Claude supplied additional mathematical and exposition review. Robert Barritz directed the investigation, arranged checks and reviews, and retains responsibility for release and corrections. No human mathematician has examined these proofs. The support distinguishes AI examination, exact graph checking and formal verification. It identifies the exact editions covered by the fresh-context AI exposition audit and subsequent editorial checks. That audit is a prospective assessment of specialist understandability, not an actual human specialist reading.

\paragraph{Tool and Computational Resource Disclosure.}
Separate Python standard-library programs construct and check literal finite examples using exact graph operations and binary linear algebra. The general formal proofs use the Lean system and dependencies identified above. No discovery solver or external AI service is needed to replay the supplied construction checks or formal-proof routes; installing the pinned tools and dependencies is a separate prerequisite. The supporting report gives dependency recipes, completed scopes and recorded local resource requirements. AI-service inference resources were not measured. No hardware-performance claim is made.

\paragraph{Reproducibility and supporting material.}
The accompanying \path{C6_LADDER_PUBLIC_SUPPORT_V1.zip}, public Version 1, contains the identical article PDF, editable source, exact claim/dependency map, formal sources and retained audits, a small separate graph checker, worked instances and reproduction instructions. Its entry guide \texttt{REPRODUCE.md} and \emph{Verification and Reproducibility Report} at \path{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.md} distinguish quick checks from strict formal reconstruction. Historical evidence is labelled separately. The article and corresponding support record are identified by \href{https://doi.org/10.5281/zenodo.23600090}{doi:10.5281/zenodo.23600090}.

\paragraph{Reuse.}
Original article, proof material and supporting code are offered under CC0 1.0 Universal. Third-party works, Lean, Mathlib and other software retain their applicable rights and notices; the support identifies the license boundaries.

\paragraph{Corrections.}
Questions, mathematical objections and readability reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the affected statement and edition. Released editions will be preserved and substantive corrections linked to the versions they affect. The author retains correction responsibility under the AIM-R process.

\end{document}